\documentclass[11pt]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\hypersetup{colorlinks=true,allcolors=blue}
\DeclareFontFamily{OMX}{cmex}{}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\DeclareFontFamily{OML}{cmm}{}
\DeclareFontShape{OML}{cmm}{m}{it}{<->cmmi10}{}
\DeclareFontShape{OML}{cmm}{b}{it}{<->cmmib10}{}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}
\newcommand{\Hom}{\operatorname{Hom}}
\title{Eventual Tree Domination of Paths: Classification and Quadratic Thresholds}
\author{Requirebuzz}\date{}
\begin{document}\maketitle
\begin{abstract}
We characterize the graphs dominated in normalized homomorphism density by every sufficiently large tree, and obtain a separate characterization when the trees have odd order or unequal bipartition sizes. For the even-order path with \(L\) edges, the universal edge threshold is at most \(2L(L-1)\); an exact threshold for a two-center family yields an asymptotic lower constant \(1/\pi\). These improve the previously reported constants \(4\) and \(1/(2\pi)\), respectively, rather than establishing quadratic order for the first time. We also characterize the trees dominating the five-vertex path.
\end{abstract}

\section{Statements and proof criteria}
All graphs are finite, simple and undirected unless specified. Write \(P_j\) for the path on \(j\) vertices. For graphs \(H,T\) having edges, write \(H\succeq T\) if every graph \(G\) with at least one vertex satisfies \(t(H,G)^{e(T)}\ge t(T,G)^{e(H)}\), where \(t(F,G)=|\Hom(F,G)|/|V(G)|^{|V(F)|}\). Isolated vertices do not affect this relation.

\begin{theorem}
For a graph \(T\) with an edge, the following are equivalent: every sufficiently large tree dominates \(T\); some even-order path dominates \(T\); every nontrivial component of \(T\) is an even-order path. In the last case, if \(L_*\ge3\) is the largest component edge count, then \(e(H)\ge 2L_*(L_*-1)\) suffices. If \(L_*=1\), every tree with an edge suffices.
\end{theorem}
Thus in Behague--Crudele--Noel--Simbaqueba \cite[Conjecture 8.1]{BCNS} one may take \(n_0(k)=2(2k-1)(2k-2)+1\) for \(k\ge2\), and \(n_0(1)=2\). The conjecture and the quadratic order were addressed previously: Stone \cite{S4100,S4105,S4209} gave successively a cubic bound, \(8L^2-18L\), and \(4L^2-6L\). Stone \cite[\S5]{S4416} obtained the lower constant \(1/(2\pi)\) by a one-center family. The improvements here are to the constants (with a two-center family for the lower bound), along with the classifications below.

\begin{theorem}
For a graph \(T\) with an edge, the following are equivalent: every sufficiently large tree with unequal bipartition sizes dominates \(T\); every sufficiently large odd-order tree dominates \(T\); every nontrivial component of \(T\) is an even-order path, \(P_3\), or \(P_5\). A tree \(H\) with an edge satisfies \(H\succeq P_5\) exactly when \(e(H)\ge4\) and its bipartition sizes are unequal.
\end{theorem}

Here are two tools, in the spirit of \cite[Lemmas 2.6 and 2.12]{BCNS}. Let \(H\) be an \(m\)-edge tree and \(P=P_{L+1}\). A random homomorphism \(\phi:H\to P\) suffices to prove \(H\succeq P\) if its expected edge-fibre sizes \(B_e\) all equal \(m/L\) and its expected vertex-fibre sizes \(A_i\) are at most \(m/L\). For a proof let \(X\) be uniform on \(\Hom(P,G)\) (the edgeless case of \(G\) is trivial), and define \(D_i=\log|V(G)|-\mathrm H(X_i)\) and \(I_{ij}\) the mutual information along edge \(ij\). The path law is Markov by factoring the extensions to both sides of a fixed position. Thus \(-\log t(P,G)=\sum_iD_i+\sum_{ij}I_{ij}\). For fixed \(\phi\), generate a random \(H\to G\) by starting at a root with the corresponding marginal and using the corresponding conditional law independently for children. Its exact entropy defect is \(\sum_vD_{\phi(v)}+\sum_{uv}I_{\phi(u)\phi(v)}\), which bounds \(-\log t(H,G)\) from above by maximality of uniform entropy. Averaging proves the criterion. Since
\[
 \E\sum_{\phi(v)=i}(\deg_H(v)-2)=\sum_{e\ni i}B_e-2A_i,
 \tag{1}
\]
with uniform \(B_e\) it suffices to control the left side from below by zero at interior vertices. The endpoint bounds hold automatically from degree at least one.

Conversely, assign nonnegative costs \(\alpha_i,\beta_e\) to the vertices and edges of \(T\), with total \(S\). Suppose every \(H\to T\) has pulled-back cost \(\ge D_0\), counted with multiplicity, and \(mS<e(T)D_0\). Then \(H\not\succeq T\). For \(\varepsilon\downarrow0\), make a block of mass \(\varepsilon^{\alpha_i}/|V(T)|\) for each vertex of \(T\), leave the rest isolated, and give block pair \(ij\) edge probability \(\varepsilon^{\beta_{ij}}\) on edges of \(T\), zero otherwise. The identity contribution to \(t(T)\) is at least \(|V(T)|^{-|V(T)|}\varepsilon^S\), whereas every nonzero term of \(t(H)\) is bounded in total by \(\varepsilon^{D_0}\). This strictly violates the claimed inequality for some \(\varepsilon\). Finite simple graphs approximate the two densities simultaneously: sample block labels independently and sample each unordered edge independently conditional on the labels. Colliding vertex choices affect the mean by \(O(1/n)\); pairs of maps with disjoint images are independent, giving variance \(O(1/n)\) for each fixed density.

\section{The universal upper bound}
Assume \(L\ge3\) odd and \(m\ge2L(L-1)\); the case \(L=1\) is a bipartition map. Let \(\ell\) be the number of leaves of \(H\).

\paragraph{Many leaves: a marginal construction.}
Suppose \(\ell\ge L\). Label the path \(0,\ldots,L\), set \(\pi_i=\deg_P(i)/(2L)\), \(\nu=(\delta_0+\delta_L)/2\), \(h_i=\nu_i-\pi_i\). We prescribe \(p_v(i)=\pi_i+u_vh_i\), choosing \(\sum_v u_v=1\) and \(\sum_v\deg(v)u_v=0\).
If \(\ell\ge2L-2\), choose \(u_v=(2m-\ell)/(\ell(m-1))\) at leaves and \(-1/(m-1)\) elsewhere. Both identities follow by using \(\sum_v \deg(v)=2m\). We have \(|u_v|\le2/\ell\le1/(L-1)\) and no adjacent positives.
If \(L\le\ell\le2L-3\), let \(b\le\ell-2\) count branch vertices and \(a\) count degree-two vertices not adjacent to leaves. Then \(a\ge m+1-2\ell-b>2(b-1)\), since \(2\ell+3b-2\le10L-23<2L(L-1)+1\). With \(c=1/(\ell-1)\), take \(u_v=c\) at leaves, \(-c\) at branch vertices, zero at degree-two vertices adjacent to leaves, and \(c(b-1)/a\) at the remaining vertices. The identities follow from the branch-surplus sum \(\ell-2\). Again \(|u_v|\le1/(L-1)\), while any adjacent pair of positives has both values at most \(c/2\le1/(L+1)\).

For a tree edge \(vw\), the allowed-pair graph between the two copies of the label set consists of two alternating paths. Initially assign \(1/(2L)\) to each allowed pair, yielding marginals \(\pi\) on both sides. On the alternating path starting with label zero at \(v\), change the mass of pair \(r,r+1\) by \(z_r\), given by
\[
 2Lz_r=\begin{cases}
 (L-1-r)u_v+ru_w,&r\ \mathrm{even},\\
 -(L-r)u_v-(r+1)u_w,&r\ \mathrm{odd}.
 \end{cases}
\]
The other alternating path exchanges \(v,w\). This follows recursively from the specified changes to marginals: \(2Lh_i=-2\) at interior labels and \(L-1\) at ends. The even rows are at least \(-1\) by the bound \(1/(L-1)\). For odd rows each coefficient in absolute value is at most \(L-1\); if both values are positive, their bounds \(1/(L+1)\) work because the coefficient sum in absolute value is \(L+1\). Hence all pair masses are nonnegative. The tree lets us glue the joints from a root using conditional distributions (zero-mass conditions are irrelevant). Then \(A_i=m\pi_i+\nu_i\le m/L\), and the incident sums of the \(B_e\) are \(2m\pi_i\). Recursion from a path endpoint forces all \(B_e=m/L\).

\paragraph{Few leaves: two arms and a fixed point.}
Suppose \(\ell<L\). Suppress degree-two vertices to obtain a skeleton with at most \(2\ell-3\) chains. A chain is long if its length is at least \(L\). At least one is long by the edge count. If exactly one is long, its length is at least \(m-(2\ell-4)(L-1)\ge2L\). Contract the short chains in the skeleton and take two different leaves of the resulting tree. Their preimages \(F_1,F_2\) are subtrees built of short chains, possibly single vertices. Each has one attachment \(x_a\) to a long chain, \(a=1,2\); proceed \(L\) steps along it to \(y_a\) on a path \(Q_a\). These paths are edge-disjoint: if the contracted tree has multiple edges the two use different chains; on one chain there are at least \(2L\) edges. They can meet only at the \(y_a\). The remaining connected middle subtree \(M\) includes both \(y_a\), and has two outgoing edges. The number \(r_0\) of edges outside \(M\) is at most \((2\ell-4)(L-1)+2L<m\).

Temporarily map \(M\) to edge \(j\) of the target path by bipartition, choosing the orientation uniformly. The total excess \(\sum_{v\in M}(\deg_H(v)-2)\) is zero, so its expected excess at each label is zero. For each \(F_a\), map its smaller bipartition side \(S\) to label 1 and the other side to 0, breaking ties by taking \(x_a\in S\). The excess at 1 is \(|V(F_a)|-1+\mathbf1_{x_a\in S}-2|S|\ge0\). This assignment can be changed on the interiors of short chains without affecting excess, since their vertices have degree two. For a chain with \(s<L\) edges and endpoint labels \(u,v\in\{0,1\}\), go from \(u\) up to \((s+u+v)/2\) and back down to \(v\). The turning point is an integer by parity, each edge is traversed at most twice, and the range is \(0,\ldots,(L-1)/2\), except when \(s=L-1\) and \(u=v=1\). In that case use \(1\to0\to(L-1)/2\to1\) along monotone pieces, also using each edge at most twice.

Independently of any choices for the other arm, either keep or reflect the map of \(F_a\) about the path midpoint so that \(x_a\) has opposite parity to \(y_a\). These labels can be connected in exactly \(L\) steps using each edge at most twice: for labels \(u+v\le L\), turn at \((L+u+v)/2\); otherwise reflect for the calculation. The internal vertices of \(Q_a\) have degree two. Each reflection has marginal probability \(1/2\), since the orientation on \(M\) is fair. A short chain's reflected and unreflected edge sets are disjoint, so each short chain contributes at most one expected visit to a given edge. Each \(Q_a\) contributes at most two. Write \(c_{ij}\) for the expected number of visits to edge \(i\) from outside \(M\) with this choice of \(j\), and \(C=(c_{ij})\). The column sums of \(C\) are \(r_0\); the entries satisfy \(0\le c_{ij}\le (2\ell-4)+4=2\ell\le m/L\). Consequently the affine map
\[
 p\longmapsto ((m/L)\mathbf1-Cp)/(m-r_0)
\]
maps the probability simplex into itself. Averaging the first \(N\) iterates, the image minus that average is the difference of the two end iterates divided by \(N\), so a limit point is a fixed point. Choose edge \(j\) with its fixed-point probability \(p_j\). The expected edge vector is then \((m-r_0)p+Cp=(m/L)\mathbf1\), and the interior excess conditions in (1) hold. This completes the upper bound. Multiplying the inequalities for components extends it to disjoint unions of paths.

\section{Obstructions and the odd-order classification}
Let \(q=e(T)\). The cost test shows that an even-order path with \(m\) edges cannot dominate \(T\), after removing isolates, in any of the following cases.
\begin{itemize}
\item At a vertex of degree \(d\ge3\), put cost two, and put cost one on each edge not incident to it. Every visit covers at most two incident edges, so \(D_0=m\) while \(S=2+q-d<q\).
\item For a cycle component with \(s\) edges, put cost one on its vertices and cost \((m+1)/m\) on each exterior edge. A homomorphism lands in a single component. Thus \(D_0=m+1\), \(S=s+(q-s)(m+1)/m\).
\item For an odd-order path component with \(s>0\) edges, put cost two on vertices of its smaller bipartition side and cost \((m+1)/m\) on exterior edges. The even-order source visits each side \((m+1)/2\) times, giving the same \(D_0,S\).
\end{itemize}
In all cases \(mS<qD_0\). This proves the first classification, as the first two obstructions force components to be paths.

For the second classification, let \(H\) have sides \(A,B\) with \(|A|<|B|\), \(m=e(H)\), \(y=m-2|A|\ge0\). To map to \(P_3\), send \(A\) to the center and \(B\) to a uniformly chosen endpoint. Criterion (1) or direct fibre counts apply.

For \(P_5\), take \(m\ge4\). Choose \(U=B\) with probability \((y+2)/(2y+2)\), else \(U=A\), so \(\E |U|=m/2+1\). Let \(b\) be the expected number of leaves in \(U\). Since \(\sum_{v\in B}(2-\deg(v))=y+2\), we have \(b\ge (y+2)^2/(2y+2)\ge2\). Map the other side to label 1. Send a vertex \(v\in U\) to label 0 with probability \(q_v\) and to label 2 otherwise, where
\[
 q_v=\begin{cases}
 1/2+(m-b)/(b(m-2)),&\deg(v)=1,\\
 1/2-1/(m-2),&\deg(v)\ge2.
 \end{cases}
\]
These are valid probabilities since \(2\le b\le m\). Since \(\sum_{v\in U}\deg(v)=m\), the expected degree sum mapped to 0 is \(m/2\); the expected vertex count at 0 is \(\E|U|/2+(m-\E|U|)/(m-2)=m/4+1\). Thus label 2 has expected count \(m/4\) and label 1 has \(m/2\). Uniformly reflect the whole map with probability \(1/2\): each edge and interior vertex has expectation \(m/4\), and each endpoint has \(m/8+1/2\le m/4\). Conversely all vertices of \(P_5\) of cost one give \(D_0=m+1,S=5\), so \(m\ge4\) is necessary. For balanced \(H\), a cost of two on each of the two odd labels gives \(D_0=m+1,S=4\), excluding domination.

The branch and cycle obstructions did not use the parity of \(m+1\), so only paths are possible in the second classification as well. Suppose a target component has an even length \(L\ge6\). Use an odd-order near-star with center \(o\), \(s\ge1\) branches of length two, and two branches of length one, so \(m=2s+2\). On this target component's odd labels give cost \(m^2\), with an additional one at label 3; give interior even labels cost \(m\) and the two endpoints zero. All other vertices have zero cost. Put \(K=2m^2\) and edge cost
\[
 \beta_{ij}=K-(\alpha_i+\alpha_j)/2
    -\tfrac14\,\mathbf1_{\{\text{edge incident to designated label 3}\}}.
\]
Every cost is nonnegative and \(S=Kq-1/2\): all nonzero vertex costs are on interior labels and cancel the edge corrections. For maps into the designated path the excess over \(Km\) is
\(\frac12\sum_v(2-\deg(v))\alpha_{\phi(v)}-N_3/4\), where \(N_3\le m\) counts mapped edges incident to label 3. If the center maps to an even label this is at least \(m^2-sm/2-m/4>0\) from the two short leaves. If it maps to 3, all long leaves are odd and the short leaves are interior even, giving at least \(m-s/2-m/4>0\). If it maps to any other odd label, the long leaves already cancel the center's \(m^2\) term, and any visit to 3 occurs at a long leaf. Each such visit adds \(1/2\) and costs only \(1/4\) in the edge discount. Maps into other components cost exactly \(Km\). Hence \(D_0=Km\) and \(mS<qD_0\) for arbitrarily large odd-order trees. This establishes the second classification (odd order implies unequal sides).

\section{An exact two-center threshold}
Let \(L=2h+1\), \(h\ge4\). Join centers \(x,y\) by a \(d_0\)-edge path with \(d_0\ge1\), and append to each center \(p\) two-edge branches and one one-edge branch. Denote the resulting tree by \(D_{p,d_0}\); it has \(m=4p+2+d_0\) edges. Define \(\rho_h=(2\sin(\pi/(4h-2)))^{-1}\).
\begin{theorem}
For integers \(1\le p<\rho_h\), \(D_{p,d_0}\succeq P_{L+1}\) if and only if \(m\ge(p+1)L\). In particular, for the least edge threshold \(N(L)\) valid for every tree and all larger edge counts,
\[
 \frac1\pi\le\liminf_{\substack{L\to\infty\\ L\ {\rm odd}}}\frac{N(L)}{L^2}
 \le\limsup_{\substack{L\to\infty\\ L\ {\rm odd}}}\frac{N(L)}{L^2}\le2.
\]
\end{theorem}

\paragraph{Folding and costs.}
Fold target labels \(i\mapsto\min(i,L-i)\) to levels \(0,\ldots,h\), where the folded target is a path with a loop at \(h\). Every map from a tree to this target lifts in exactly two ways to the original path, by choosing the root's lift and then extending uniquely along each edge. Following the folding and spectral constant in Stone \cite[\S5]{S4416}, number a level \(2j\) by \(j\) and a level \(2j+1\) by \(h-j\). Adjacent numbers have sum \(h\) or \(h+1\), including the loop. Two steps thus change the number by at most one.

Write \(\theta=\pi/(2h-1)\), \(v_j=\cos((j-1/2)\theta)>0\) for \(1\le j<h\), and \(f(0)=0,\ f(t)=\sum_{j=1}^tv_j\) for \(t<h\). Then \(f(h-t)=\rho_h v_t\) for \(1\le t<h\), by the cosine sum. Put
\[
 \delta=\tfrac12\min\{v_{h-1},(\rho_h-p)v_1\},\qquad f(h)=f(h-1)-\delta.
\]
Thus \(f(h-2)<f(h)<f(h-1)\). For a center of number \(t\), its long leaf numbers \(r_1,\ldots,r_p\), and its short leaf number \(u\), let
\(W=\sum_a f(r_a)+f(u)-p f(t)\).
If \(1\le t<h\), then \(f(r_a)\ge f(t-1)\) and \(u\in\{h-t,h+1-t\}\). Thus \(W\ge(\rho_h-p)v_t>0\), except at \(t=1\) where at most \(\delta\) is lost and positivity remains. At \(t=0\) its short leaf contributes \(f(h)>0\). At \(t=h\), all long leaves have numbers \(h-1\) or \(h\), giving \(W\ge0\), with equality just when the long leaves also have number \(h\) and the short leaf is 0. Equivalently the center and long leaves are then at level 1 and the short leaf at level 0.

Let \(\gamma_0>0\) be the minimum positive \(W\) among the finitely many local possibilities, \(\eta=\gamma_0/(4p+4)\), and \(K=2\max f+1\). Give each original label vertex cost \(2f(t)\) at folded number \(t\). Each edge \(ij\) has cost \(K-(\alpha_i+\alpha_j)/2\) with an additional \(\eta\) on the four edges folding to \(0\)--\(1\) or \(1\)--\(2\). Thus \(S=KL+4\eta\) as original endpoints have zero cost. The pulled-back cost is \(Km+W_x+W_y+\eta M_0\), where \(M_0\) counts uses of those four target edges. If either \(W\) is positive, the residual cost is at least \((4p+4)\eta\). Otherwise the appended branches contribute \(4p+2\) uses; the connecting path has two distinct end edges (adjacent centers cannot both lie at level 1), each contributing one more. Thus \(D_0=Km+(4p+4)\eta\) works, and \(m<(p+1)L\) gives \(mS<LD_0\).

\paragraph{Construction at and above the boundary.}
Let \(e_0=m/L\ge p+1\), \(z=e_0-p-1\). Put both centers at level 1, their short leaves at 0, and send each long branch along \(1\to0\to1\) with probability \(a\), and along \(1\to2\to1\) otherwise. If \(0\le z<1\), put \(a=1/2+z/(2p)\) and take the basic walk for the connection to be \(1\to h\to1\). Edge \(0\)--\(1\) then already has expected count \(4pa+2=2e_0\), while \(1\)--\(2\) has \(4p(1-a)+2\le2e_0\). If \(z\ge1\), put \(a=1/2\) and use the basic walk \(1\to0\to h\to1\); those two edge counts are \(2p+4,2p+2\le2e_0\). All other ordinary edges have basic count two. For odd \(d_0\), add one loop at \(h\). The basic walk is allowed since
\(d_0\ge2h-1+p(2h-3)\ge2h+1\); the remaining length is nonnegative and even.

Target expected counts \(2e_0\) on ordinary folded edges and \(e_0\) on the loop. Their deficits sum to the remaining length. If that length is positive, choose an edge proportionally to its deficit and use the entire even remainder backtracking on it (or repeating the loop). Every edge of positive deficit is accessible along the walk; \(0\)--\(1\) is omitted only in the case where it already has zero deficit. Choose the two lifts uniformly. Every original edge then has expected count \(e_0\), and the surplus \(p\) at each center cancels its \(p\) long leaves at the same level, with short leaves at endpoints. Thus (1) holds, and the domination follows.

Finally choose \(p=\lceil\rho_h\rceil-1\) and \(m=(p+1)L-1\). The corresponding connection length is positive and the cost witness excludes domination, so \(N(L)\ge L\lceil\rho_h\rceil\). Since \(\rho_h/L\to1/\pi\), this proves the lower bound. The threshold for all trees is not determined. The accompanying finite linear-program checks for the two-center family at \(L=9,11,13,15\) are illustrative; the proofs require no computation.

AI tools used: ChatGPT
\end{document}